\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1.15in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\st}[2]{\left\{\begin{smallmatrix}#1\\#2\end{smallmatrix}\right\}}
\newcommand{\sym}{\operatorname{sym}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\AI}{\operatorname{AI}}
\newcommand{\E}{\mathop{\mathbb{E}}}

\begin{document}

\hypersetup{pdftitle={Irrationality of sum tau(n)/n! and of factorial series of Hecke eigenvalues},pdfauthor={Shawn Krisman}}
\title[Factorial series of Hecke eigenvalues]{Irrationality of $\sum\tau(n)/n!$ and of factorial series of Hecke eigenvalues}
\author{Shawn Krisman}
\date{December 2026}

\begin{abstract}
Let $f=\sum a(n)q^n$ be a normalised newform of weight $w\ge2$ on $\Gamma_0(N_0)$ with rational integer
coefficients. We prove that $\sum_{n\ge1}a(n)/n!$ is irrational. In particular
$\sum_{n\ge1}\tau(n)/n!$ is irrational, where $\tau$ is Ramanujan's function, and
$\sum_{n\ge1}a_E(n)/n!$ is irrational for every elliptic curve $E/\QQ$. For weight $2$ the proof is
elementary. For weight $w\ge4$ we use the dilation grid of Tokengrinder's solution of Erd\H{o}s Problem~252,
which reduces rationality to the vanishing of a fixed integer combination of shifted Hecke eigenvalues along an
arithmetic progression. Since the eigenvalues change sign, the positivity argument that finishes the divisor-sum
case is not available. We replace it by pairing the surviving combination with its isolated term: the diagonal is a
Rankin--Selberg mean in a reduced residue class, and the off-diagonal terms are killed by Holowinsky's sieve bound
for shifted convolution sums together with the Sato--Tate law (or Hecke equidistribution for CM forms).
\end{abstract}

\maketitle

\section{Introduction}

Erd\H{o}s and Kac asked whether $\alpha_k=\sum_{n\ge1}\sigma_k(n)/n!$ is irrational for every $k$
(Monthly Problem~4518~\cite{ErdosKac}; Erd\H{o}s Problem~252~\cite{EP252}). The cases $k\le2$ were settled in the
published solution of that problem~\cite{Breusch} (for $k=1$ see also the criterion of Erd\H{o}s and
Straus~\cite{ErdosStraus}, as noted in~\cite{SchlagePuchta}). The case $k=3$ was proved by
Schlage-Puchta~\cite{SchlagePuchta} and independently by Friedlander, Luca and Stoiciu~\cite{FLS}, and the case $k=4$
by Pratt~\cite{Pratt}. The problem was then solved for every $k$ by Tokengrinder~\cite{Tokengrinder}, together with a
Lean formalisation; this work is unrefereed, standard axioms are claimed for the Lean proof, and we have not built it.
The method has since been extended to linear independence and to related arithmetic functions in a series of
unrefereed preprints by twinheterodox~\cite{TH272,TH147,TH353,TH511}. All of these numerators are \emph{positive}
multiplicative functions, and positivity enters the last step of the argument in an essential way.

In this paper the numerators are Fourier coefficients of modular forms, which change sign.

\begin{theorem}\label{thm:main}
Let $f=\sum_{n\ge1}a(n)q^n$ be a normalised newform of weight $w\ge2$ on $\Gamma_0(N_0)$ with $a(n)\in\ZZ$ for all
$n$. Then $\sum_{n\ge1}a(n)/n!$ is irrational.
\end{theorem}

\begin{corollary}\label{cor:tau}
$\displaystyle\sum_{n\ge1}\frac{\tau(n)}{n!}=-0.04290001117902447307908824706120634110\ldots$ is irrational. For every
elliptic curve $E/\QQ$, $\sum_{n\ge1}a_E(n)/n!$ is irrational.
\end{corollary}

The second statement is the case $w=2$ by modularity; for $w=2$ the proof is elementary (\S\ref{sec:elem}).
For $w\ge4$ we follow Tokengrinder's architecture~\cite{Tokengrinder}:
\begin{enumerate}
\item rationality makes the factorial-scaled tails $T(n)=(n-1)!\sum_{m\ge n}a(m)/m!$ eventually integral;
\item an exact Stirling expansion of $T(n+1)$ in powers of $1/(n+j)$ and a grid of pairwise coprime dilations
$p_e$, pinned by the Chinese remainder theorem, cancel every order except the last one;
\item the result is that a fixed integer combination $V(N)=\sum_sC_s\lambda(N+s)$ of normalised eigenvalues tends
to $0$ along an arithmetic progression, where one shift $s^*$ occurs exactly once.
\end{enumerate}
For $\sigma_k$ the contradiction comes from the progression means of $\sigma_k(m)/m^k$, which are positive and change by
a computable factor under a fresh prime refinement. For $\lambda=a/n^{(w-1)/2}$ all such means vanish. Our replacement
(Step~$4'$) is to average $V(N)\lambda(N+s^*)$ instead:
\[
\E_t\bigl[V(N_t)\lambda(N_t+s^*)\bigr]
 =C_{s^*}\,\E_t\bigl[\lambda(N_t+s^*)^2\bigr]+\sum_{s\ne s^*}C_s\,\E_t\bigl[\lambda(N_t+s)\lambda(N_t+s^*)\bigr].
\]
The left side tends to $0$. The diagonal is a Rankin--Selberg mean in a reduced residue class, which is positive
(Lemma~\ref{lem:diag}); the off-diagonal terms tend to $0$ by Holowinsky's bound~\cite{Holowinsky} for
$\sum|\lambda(n)\lambda(n+h)|$, whose saving comes from $\E|\lambda(p)|<1$, i.e.\ from Sato--Tate~\cite{BLGHT}
(Lemma~\ref{lem:off}). Neither positivity of $a(n)$, nor Lehmer's conjecture, nor any unproved hypothesis is needed.

In \S\ref{sec:elem} we also record two routine applications of the classical criterion for factorial series with
integer numerators $u(m)=o(m)$ (Lemma~\ref{lem:classical}): bounded numerators twisted by a polynomial,
$\sum\varepsilon(n)n^j/n!$, can be rational only if $\varepsilon$ is eventually periodic (Proposition~\ref{thm:periodic}),
so that $\sum\lambda(n)n^j/n!$ and $\sum\mu(n)n^j/n!$ are irrational for every $j\ge0$
(Corollary~\ref{cor:liouville}).

\subsection*{What is new} Steps (1)--(3) are Tokengrinder's, applied to a signed numerator of half-integral
size $n^{(w-1)/2+o(1)}$. New here are: Step~$4'$ (\S\ref{sec:proof}); a change of the grid parameters
(\S\ref{sec:grid}): the spacing must be divisible by all primes up to $KF$, not only up to $F$, for the isolated
term to sit in a reduced class (with Tokengrinder's spacing $F!$ this fails for some admissible primes $B$ when $K=3$
or $K=5$, Remark~\ref{rem:R1}); and the CM case, where the spacing must also be divisible by the discriminant
(Remark~\ref{rem:CM}). In \S\ref{sec:phi} we record, with Tokengrinder's grid and original Step~4, the
irrationality of $\sum\varphi(n)^k/n!$ for every $k\ge1$.

\subsection*{Verification status} Tokengrinder's argument for $\sigma_k$ is formalised in Lean~\cite{Tokengrinder}
(unrefereed; standard axioms claimed); we have not built that development and use only its exposition. The modifications in this paper are not formalised. The
analytic inputs are cited theorems: Deligne's bound and Galois representations~\cite{DeligneWeil,DeligneBourbaki},
Gelbart--Jacquet~\cite{GelbartJacquet}, Hecke~\cite{Hecke}, Sato--Tate~\cite{BLGHT}, Holowinsky~\cite{Holowinsky},
Wiener--Ikehara~\cite{Korevaar} and Chebotarev.

\section{Preliminaries}\label{sec:prelim}

Throughout, $f$ is as in Theorem~\ref{thm:main}. Trivial character forces $w$ to be even. Put
$\kappa=(w-1)/2$ and $\lambda(n)=a(n)/n^\kappa$. We use:
\begin{enumerate}
\item[(M)] $\lambda$ is multiplicative;
\item[(D)] $|\lambda(n)|\le d(n)$ for all $n$ (Deligne~\cite{DeligneWeil}; at $p\mid N_0$ one has
$\lambda(p^k)=\lambda(p)^k$ with $|\lambda(p)|\le p^{-1/2}$); hence $|a(n)|\ll_\epsilon n^{\kappa+\epsilon}$;
\item[(H)] $a(p^2)=a(p)^2-p^{w-1}$ for $p\nmid N_0$.
\end{enumerate}
For any $a:\NN\to\ZZ$ with $\sum a(n)/n!$ convergent put $T(n)=(n-1)!\sum_{m\ge n}a(m)/m!$. Then
$T(n)=a(n)/n+T(n+1)/n$, and if $\sum a(m)/m!=r/s\in\QQ$ then $T(n)\in\ZZ$ for $n>s$, since both $(n-1)!\,r/s$ and
$(n-1)!\sum_{m<n}a(m)/m!$ are integers.

\section{Elementary results}\label{sec:elem}

The following criterion is classical.

\begin{lemma}\label{lem:classical}
Let $u:\NN\cup\{0\}\to\ZZ$ satisfy $u(m)=o(m)$. If $\sum_{m\ge0}u(m)/m!\in\QQ$, then $u(m)=0$ for all large $m$.
\end{lemma}

\begin{proof}
With $T(n)=(n-1)!\sum_{m\ge n}u(m)/m!$ as in \S\ref{sec:prelim}, $T(n)\in\ZZ$ for large $n$, and if $|u(m)|\le\delta m$
for $m\ge n$ then $|T(n)|\le\delta\sum_{r\ge0}(n+r)/(n(n+1)\cdots(n+r))\le\delta(1+1/(n-1))$. So $T(n)\to0$, hence
$T(n)=0$ for large $n$, and $u(n)=nT(n)-T(n+1)=0$.
\end{proof}

It is also the case $a_n=n$ of the rationality criterion of Erd\H{o}s and Straus~\cite[Thm.~2.1]{ErdosStraus}: that
criterion gives integers $c_n$ and $B\ge1$ with $Bu(n)=nc_n-c_{n+1}$ and $|c_{n+1}|<n/2$ for large $n$, and
$u(n)=o(n)$ forces $c_n=0$, hence $u(n)=0$, for large $n$.

\begin{proposition}\label{prop:w2}
Theorem~\ref{thm:main} holds for $w=2$.
\end{proposition}

\begin{proof}
This is Lemma~\ref{lem:classical} with $u=a$ (and $u(0)=0$): by (D), $|a(m)|\le d(m)m^{1/2}=o(m)$, so $a(m)=0$ for
large $m$. For a large prime $p\nmid N_0$ this gives $a(p)=a(p^2)=0$, contradicting (H): $a(p^2)=-p$.
\end{proof}

\begin{proposition}\label{thm:periodic}
Let $\varepsilon:\NN\to\ZZ$ be bounded and $j\ge0$. If $\sum_{n\ge1}\varepsilon(n)n^j/n!\in\QQ$ then
$\sum_{k=0}^j\st{j}{k}\varepsilon(m+k)=0$ for all large $m$, and $\varepsilon$ is eventually periodic.
\end{proposition}

\begin{proof}
Put $\varepsilon(0)=0$. Since $n^j=\sum_{k}\st jk n(n-1)\cdots(n-k+1)$, we have $n^j/n!=\sum_{k\le\min(j,n)}\st jk/(n-k)!$,
so
\[
\sum_{n\ge1}\frac{\varepsilon(n)n^j}{n!}=\sum_{m\ge0}\frac{u(m)}{m!},\qquad u(m)=\sum_{k=0}^j\st jk\varepsilon(m+k).
\]
Here $u$ is bounded and integer-valued, so Lemma~\ref{lem:classical} gives $u(m)=0$ for large $m$. Since $\st jj=1$,
$\varepsilon(m+j)$ is determined by the vector $(\varepsilon(m),\dots,\varepsilon(m+j-1))$, which takes finitely many
values; so $\varepsilon$ is eventually periodic.
\end{proof}

\begin{corollary}\label{cor:liouville}
For every $j\ge0$, $\sum_{n\ge1}\lambda(n)n^j/n!$ and $\sum_{n\ge1}\mu(n)n^j/n!$ are irrational, where $\lambda$ and
$\mu$ are the Liouville and M\"obius functions.
\end{corollary}

\begin{proof}
If $\lambda$ is eventually periodic with period $P$, then $\lambda(Pn)=\lambda(Pn+P)$ for large $n$, so
$\lambda(n)=\lambda(P)\lambda(Pn)$ is eventually constant, which is false ($\lambda(p)=-1$, $\lambda(p^2)=1$). If $\mu$
is eventually periodic with period $P$, take a prime $q\nmid P$: every class mod $P$ contains large multiples of
$q^2$, so $\mu$ is eventually $0$, which is false.
\end{proof}

\begin{remark}
The cases $j=0$, i.e.\ the irrationality of $\sum\mu(n)/n!$ and $\sum\lambda(n)/n!$, are immediate from
Lemma~\ref{lem:classical} and are presumably folklore, although we have not found them in print; the cases $j\ge1$
are equally routine. Proposition~\ref{thm:periodic} is sharp: $\sum(-1)^{n+1}n^2/n!=0$, and for $j=2$ the relation
$\varepsilon(m+1)+\varepsilon(m+2)=0$ is satisfied by $\varepsilon(n)=(-1)^{n+1}$. If $\varepsilon$ is odd-valued then
$u(m)\equiv B_j\pmod 2$, where $B_j=\sum_k\st jk$ is the Bell number, and $B_j$ is odd unless $j\equiv2\pmod 3$; so for
$j\not\equiv2\pmod3$ an odd-valued $\varepsilon$ is excluded at once.
\end{remark}

\section{The grid}\label{sec:grid}

From now on $w\ge4$. Put $K=(w-2)/2\ge1$, so that $\kappa=K+\tfrac12$. Let $b=K+2$, $F=b^K-1$, and let
$\mathcal V=\{0,\dots,K+1\}^K$. For $e\in\mathcal V$ put
\[
I_e=\sum_{a<K}e_ab^a,\qquad J_e=\sum_{a<K}(a+1)e_ab^a,\qquad
w_e=\prod_{a<K}(-1)^{K+1-e_a}\binom{K+1}{e_a}.
\]
Then $0\le I_e\le F$, $J_e\le KI_e$, $e\mapsto I_e$ is injective, and $I_e=0$ iff $e=0$.

\begin{definition}[Parameters]\label{def:params}
Let $d_f=|d_{\mathbf K}|$ if $f$ has complex multiplication by the imaginary quadratic field $\mathbf K$ and $d_f=1$
otherwise. Put $D=(KF)!\,d_f$. Let $B$ be a prime with
\[
B\equiv1\pmod D,\qquad B>KDF,\qquad B>N_0,\qquad a(B)\ne0 .
\]
Such primes exist (Lemma~\ref{lem:B}). Put $p_e=B+DI_e$, $t_e=DJ_e$, $s_{e,j}=(j+1)p_e-t_e$ for $0\le j\le K$, and
$Q=\prod_{e\in\mathcal V}p_e^2$.
\end{definition}

Tokengrinder takes $D=F!$ and $B=1+KDF$, which need not be prime. Every grid lemma below uses only $F!\mid D$, $B\equiv1\pmod D$ and
$B>KDF$, except the second half of (G1), which uses $(KF)!\mid D$ and is needed only in \S\ref{sec:isolated}.

\begin{lemma}\label{lem:grid}
\begin{enumerate}
\item[(G1)] $p_e\equiv1\pmod D$; in particular no prime $\le KF$ divides any $p_e$.
\item[(G2)] The $p_e$ are pairwise coprime.
\item[(G3)] $0\le t_e<B$, every $s_{e,j}$ is positive, and $s_{e,j}=(j+1)B+\sum_{a<K}(j-a)Db^ae_a$.
\item[(G4)] $s_{e,j}=(K+1)B$ if and only if $(e,j)=(0,K)$.
\item[(G5)] There is $A$ with $A\equiv t_e\pmod{p_e^2}$ for all $e$. If $N\equiv A\pmod Q$ and $N\ge B$, then
$n_e=(N-t_e)/p_e$ is an integer, $p_e(n_e+j+1)=N+s_{e,j}$, and $\gcd(p_e,n_e+j+1)=1$.
\item[(G6)] For $j<K$, $\ell\le K$ and any $g:\NN\to\RR$: $\sum_ew_ep_e^\ell g(s_{e,j})=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(G1) is clear. (G2): a common prime $l$ of $p_e,p_{e'}$ divides $D(I_{e'}-I_e)$ and not $D$, so $l\le F$ and $l\mid D$,
a contradiction. (G3): $t_e\le DKF<B$, and the formula follows by expanding $(j+1)p_e-t_e$. (G4): for $j<K$,
$s_{e,j}\le Kp_e\le KB+KDF<(K+1)B$; for $j=K$, $s_{e,K}=(K+1)B+D\Delta_e$ with
$\Delta_e=(K+1)I_e-J_e=\sum_{a<K}(K-a)e_ab^a\ge I_e$. (G5): CRT by (G2); $p_e^2\mid N-t_e$ gives $p_e\mid n_e$, and
$j+1\le K+1\le F$ divides $D$, which is prime to $p_e$. (G6): by (G3), the coordinate $e_j$ does not occur in
$s_{e,j}$, while $p_e^\ell$ is a polynomial of degree $\ell<K+1$ in $e_j$; the order-$(K+1)$ finite difference in
$e_j$ annihilates it~\cite[\texttt{grid\_core\_cancel}]{Tokengrinder}.
\end{proof}

\section{The survivor}\label{sec:survivor}

Let $D_h(x)=1/\prod_{a<h}(x-a)$ and expand $D_{j+1}(x)=\sum_{i\le K}\st ij x^{-i-1}+E_j(x)$ with
$0\le E_j(x)\le(K+1)^{K+1}x^{-K-2}$ for $x\ge K+1$~\cite[\texttt{stirlingErr\_bounds}]{Tokengrinder}. Splitting
$T(n+1)$ after $K+1$ terms gives
\begin{equation}\label{eq:tail}
T(n+1)=\sum_{j\le K}\sum_{i\le K}\st ij\frac{a(n+j+1)}{(n+j+1)^{i+1}}+R(n),\qquad R(n)=O(n^{-3/2+\epsilon}).
\end{equation}
Indeed, the omitted tail is $\sum_{r\ge0}a(n+r+K+2)/((n+1)\cdots(n+r+K+2))$; writing
$|a(m)|\le C_\epsilon m^{K+1}m^{\epsilon-1/2}\le C_\epsilon m^{K+1}(n+1)^{\epsilon-1/2}$ and using
$(n+1+r+d)^d/((n+1)\cdots(n+r+d+1))\le d^d(n+1)^{-r-1}$ with $d=K+1$~\cite[\texttt{poly\_block\_le}]{Tokengrinder}, it
is $O(n^{-3/2+\epsilon})$; the Stirling remainders contribute
$O(x^{K+1/2+\epsilon}\cdot x^{-K-2})$.

\begin{proposition}\label{prop:survivor}
Suppose $\sum a(n)/n!\in\QQ$, and let $N_t=A+Qt$. Then, as $t\to\infty$,
\[
V(N_t):=\sum_{e\in\mathcal V}\sum_{j\le K}c_{e,j}\,\lambda(N_t+s_{e,j})=O(N_t^{-1+\epsilon}),\qquad
c_{e,j}=w_ep_e^{K+1}\st Kj .
\]
Grouping equal shifts, $V(N)=\sum_sC_s\lambda(N+s)$ with $C_{s^*}=B^{K+1}$ for $s^*=(K+1)B$.
\end{proposition}

\begin{proof}
Write $N=N_t$ and $W(N)=\sum_ew_ea(p_e)T(n_e+1)$; it is an integer for large $t$. By (G5) and (M),
\[
a(p_e)\frac{a(n_e+j+1)}{(n_e+j+1)^{i+1}}=p_e^{i+1}\frac{a(N+s_{e,j})}{(N+s_{e,j})^{i+1}} .
\]
Insert \eqref{eq:tail} at $n=n_e$, multiply by $w_ea(p_e)$ and sum over $e$. For $i<K$ the rows with $j<K$ vanish
by (G6) with $\ell=i+1$, and $\st iK=0$. Only $i=K$ survives, and $a(x)/x^{K+1}=\lambda(x)x^{-1/2}$, so
\[
W(N)=\sum_{e,j}c_{e,j}\frac{\lambda(N+s_{e,j})}{(N+s_{e,j})^{1/2}}+\sum_ew_ea(p_e)R(n_e).
\]
The first sum is $O(N^{-1/2+\epsilon})$ and the second $O(N^{-3/2+\epsilon})$ since $n_e\asymp N/p_e$. So $W(N)\to0$,
hence $W(N)=0$ for large $t$, and the first sum is $O(N^{-3/2+\epsilon})$. Multiply by $N^{1/2}$ and use
$(1+s/N)^{-1/2}=1+O(1/N)$ and $|\lambda|\ll N^\epsilon$. Finally, by (G4) the shift $s^*$ occurs only for $(0,K)$,
so $C_{s^*}=w_0B^{K+1}\st KK=(-1)^{K(K+1)}B^{K+1}=B^{K+1}$.
\end{proof}

No sign condition on $a$ was used.

\section{The isolated term}\label{sec:isolated}

\begin{lemma}\label{lem:isolated}
Let $N_t=A+Qt$ and $s^*=(K+1)B$. Then $N_t+s^*=Bm_t$ with $m_t=c+Q't$, where $Q'=Q/B=B\prod_{e\ne0}p_e^2$,
$c=(A+s^*)/B$, and $\gcd(c,Q')=1$. Consequently $\lambda(N_t+s^*)=\lambda(B)\lambda(m_t)$.
\end{lemma}

\begin{proof}
Since $t_0=0$, $B^2\mid N_t$, so $N_t+s^*=B(N_t/B+K+1)$ with $N_t/B+K+1\equiv K+1\not\equiv0\pmod B$. For $e\ne0$,
modulo $p_e$ we have $N_t\equiv DJ_e$ and $B\equiv-DI_e$, so $N_t+s^*\equiv-D\Delta_e$ with
$1\le I_e\le\Delta_e\le KI_e\le KF$. All prime factors of $\Delta_e$ are $\le KF$, and by (G1) none divides $p_e$; also
$\gcd(p_e,D)=1$. Hence $\gcd(p_e,N_t+s^*)=1$ and $\gcd(m_t,Q')=1$. The last claim follows from (M).
\end{proof}

\begin{remark}\label{rem:R1}
With $D=F!$ the lemma fails for some admissible primes $B$ (prime, $B\equiv1\pmod D$, $B>KDF$): for $K=3$,
$e=(4,4,3)$ has $\Delta_e=127>F=124$, and the prime $B=1+124!\cdot5491$ satisfies $B\equiv-99\cdot124!\pmod{127}$, so
$127\mid\gcd(p_e,N_t+s^*)$ for all $t$. For $K=5$ there are $142$ vertices with a prime factor of $\Delta_e$ in
$(F,KF]$, each excluding a residue class of $B$. The failure is not universal (the smallest admissible prime for
$K=3$, $B=1+124!\cdot373$, is unaffected), and Tokengrinder's own $B=1+KDF$, which need not be prime, is not the $B$
used here; the point is that $D=F!$ does not make the lemma a theorem. Note also that the progression modulus is $Q$
alone; adding a condition on $N$ modulo $D$ or modulo a fresh prime could make the class of $m_t$ non-reduced.
\end{remark}

\section{Analytic inputs}\label{sec:analytic}

\begin{lemma}\label{lem:B}
There are infinitely many primes $B$ as in Definition~\ref{def:params}.
\end{lemma}

\begin{proof}
Fix an odd prime $\ell$ and let $\bar\rho:\Gal(\overline\QQ/\QQ)\to\mathrm{GL}_2(\FF_\ell)$ be the reduction of
Deligne's $\ell$-adic representation attached to $f$~\cite{DeligneBourbaki}; it is unramified outside $\ell N_0$ and
$\operatorname{tr}\bar\rho(\mathrm{Frob}_p)\equiv a(p)\pmod\ell$ for $p\nmid\ell N_0$. Let $L$ be the field cut out by
$\bar\rho$. By Chebotarev, a positive proportion of primes split completely in $L(\zeta_D)$. Such a prime $p$ with
$p\nmid\ell N_0$ (true for all large $p$) has $\bar\rho(\mathrm{Frob}_p)=1$, so it satisfies $p\equiv1\pmod D$ and
$a(p)\equiv2\pmod\ell$, hence $a(p)\ne0$.
\end{proof}

If $f$ has no CM one can instead use Serre's theorem that the primes with $a(p)=0$ have density
zero~\cite{Serre}.

For $f=\Delta$ one can take $\ell=691$: since $691\le KF$, $691\mid D$, and Ramanujan's congruence gives
$\tau(B)\equiv1+B^{11}\equiv2\pmod{691}$. If $f$ has CM by $\mathbf K$, then $d_f\mid D$ gives $\chi_{\mathbf K}(B)=1$,
so $B$ splits in $\mathbf K$.

\begin{lemma}[Diagonal]\label{lem:diag}
Let $q\ge1$ and $\gcd(c,q)=1$; if $f$ has CM by $\mathbf K$ assume also $\gcd(q,d_{\mathbf K})=1$. Then
\[
\lim_{X\to\infty}\frac1X\sum_{t<X}\lambda(c+qt)^2=\mu_{f,q}>0 .
\]
\end{lemma}

\begin{proof}
For a Dirichlet character $\chi$ mod $q$ let $D_\chi(s)=\sum_{(n,q)=1}\lambda(n)^2\chi(n)n^{-s}$, so that
$D_c(s):=\sum_{n\equiv c\,(q)}\lambda(n)^2n^{-s}=\varphi(q)^{-1}\sum_\chi\bar\chi(c)D_\chi(s)$; all converge absolutely
for $\Re s>1$. For $p\nmid qN_0$ with Satake parameters $\alpha,\beta=\alpha^{-1}$ ($|\alpha|=1$) and
$Y=\chi(p)p^{-s}$,
\[
\sum_{k\ge0}\lambda(p^k)^2Y^k=\frac{1+Y}{(1-Y)(1-\alpha^2Y)(1-\beta^2Y)}=\frac{L_p(s,\chi)L_p(s,\sym^2f\otimes\chi)}{L_p(2s,\chi^2)}.
\]
Hence, with $S$ the set of primes dividing $qN_0$ and $L^S$ the partial $L$-functions,
\[
D_\chi(s)=\frac{L^S(s,\chi)L^S(s,\sym^2f\otimes\chi)}{L^S(2s,\chi^2)}\prod_{p\mid N_0,\,p\nmid q}\bigl(1-\lambda(p)^2\chi(p)p^{-s}\bigr)^{-1};
\]
the removed Euler factors are entire, $1/L^S(2s,\chi^2)$ is holomorphic for $\Re s>\frac12$, and the last product is
holomorphic and non-zero for $\Re s>-1$.

\emph{Non-CM.} $\sym^2\pi_f$ is cuspidal on $\mathrm{GL}_3$~\cite{GelbartJacquet}, so $L(s,\sym^2f\otimes\chi)$ is
entire for every $\chi$~\cite{GodementJacquet} (see also~\cite{Shimura}), and $L(1,\sym^2f)\ne0$~\cite{JacquetShalika}.

\emph{CM.} Write $\pi_f=\AI(\psi)$ for a unitary Hecke character $\psi$ of $\mathbf K$ with infinity type
$z\mapsto(z/|z|)^{w-1}$ (the unitary normalisation, used also in Lemma~\ref{lem:off}). Triviality of the
central character gives $\psi|_{\mathbb A_\QQ^\times}=\chi_{\mathbf K}$, hence $\psi\psi^c=1$ and
$\sym^2\pi_f=\AI(\psi^2)\oplus\chi_{\mathbf K}$. Thus
$L(s,\sym^2f\otimes\chi)=L(s,\psi^2\cdot\chi\circ N_{\mathbf K/\QQ})\,L(s,\chi\chi_{\mathbf K})$. The first factor is the
$L$-function of a Hecke character of infinite order, hence entire and non-zero at $s=1$~\cite{Hecke}. The second is
entire unless $\chi\chi_{\mathbf K}$ is principal, which would require $d_{\mathbf K}\mid q$; this is excluded.

In both cases $D_\chi$ is holomorphic on $\Re s\ge1$ for $\chi\ne\chi_0$, and $D_{\chi_0}$ has a simple pole at
$s=1$ whose residue $r_q$ is a product of non-zero factors (among them $L(1,\sym^2f)$, resp.\ $L(1,\psi^2)$ and
$L(1,\chi_{\mathbf K})$, and finitely many local factors), hence $r_q\ne0$. The local factors are non-zero because
each Euler factor removed at a prime $p\in S$, including the ramified factors of $\sym^2f$ at $p\mid N_0$, has the form
$L_p(s,\cdot)=\prod_i(1-\gamma_ip^{-s})^{-1}$ with local parameters $|\gamma_i|\le1$ (by Deligne's bound for
$p\nmid N_0$, and from the explicit ramified local types for $p\mid N_0$, resp.\ since $\psi$ is unitary), so that
$L_p(1,\cdot)^{-1}=\prod_i(1-\gamma_i/p)\ne0$; the same holds for $L_p(2,\chi_0^2)^{-1}=1-p^{-2}$. Moreover
$r_q=\lim_{s\to1^+}(s-1)D_{\chi_0}(s)\ge0$ since $D_{\chi_0}(s)>0$ for real $s>1$. Thus $D_c(s)-r_q\varphi(q)^{-1}(s-1)^{-1}$ extends holomorphically to a
neighbourhood of $\Re s\ge1$, and $D_c$ has non-negative coefficients. The Wiener--Ikehara theorem~\cite{Korevaar} gives
$\sum_{n\le x,\,n\equiv c\,(q)}\lambda(n)^2\sim r_qx/\varphi(q)$, and the lemma follows with
$\mu_{f,q}=qr_q/\varphi(q)$.
\end{proof}

For prime $q$ and smooth weights a much stronger statement is due to Kowalski--Lin--Michel~\cite[Thm.~1.3]{KLM}.
Only holomorphy on $\Re s\ge1$ was used; no non-vanishing on the line $\Re s=1$ away from $s=1$ is needed.

\begin{remark}\label{rem:CM}
Without $d_{\mathbf K}\mid D$ the diagonal can vanish. If every prime of $d_{\mathbf K}$ divides $Q'$ and
$\chi_{\mathbf K}(c)=-1$, every $m_t$ has an inert prime to an odd power, so $\lambda(m_t)=0$ identically; the extra pole
of $D_{\chi_{\mathbf K}}$ cancels the main term. This happens for $w=6$, CM by $\QQ(\sqrt{-43})$, $D=15!$.
\end{remark}

\begin{lemma}[Off-diagonal]\label{lem:off}
For every fixed $h\ne0$, $\sum_{n\le x}|\lambda(n)\lambda(n+h)|=o(x)$.
\end{lemma}

\begin{proof}
Holowinsky's Theorem~2~\cite{Holowinsky} applies to any multiplicative $\lambda_1,\lambda_2$ with
$|\lambda_i|\le\tau_m$; by (D) we may take $m=2$. It gives, for $0<\epsilon<1$,
\[
\sum_{n\le x}|\lambda(n)\lambda(n+h)|\ll_{\epsilon,h}\frac{x(\log x)^\epsilon}{(\log x)^2}\prod_{p\le z}\Bigl(1+\frac{|\lambda(p)|}p\Bigr)^2,
\qquad z=\exp\Bigl(\frac{\log x}{\epsilon\log\log x}\Bigr).
\]
It suffices that $\sum_{p\le y}|\lambda(p)|/p\le(\theta+o(1))\log\log y$ with $\theta<1$. If $f$ has no CM, the
Sato--Tate law~\cite{BLGHT} with the continuous test function $|2\cos\vartheta|$ and partial summation give
$\theta=\int_0^\pi|2\cos\vartheta|\tfrac2\pi\sin^2\vartheta\,d\vartheta=\tfrac{8}{3\pi}$, so the bound is
$x(\log x)^{-2+16/(3\pi)+2\epsilon+o(1)}$, with $-2+16/(3\pi)\approx-0.302$. (Without Sato--Tate, some $\theta<1$
already follows from the analytic properties of the symmetric square and fourth power $L$-functions~\cite{KimShahidi},
as in~\cite{Holowinsky}.) If $f$ has CM, $\lambda(p)=0$ at inert $p\nmid N_0$, and at split
$p=\mathfrak p\bar{\mathfrak p}$, $\lambda(p)=2\cos\vartheta_{\mathfrak p}$ with $e^{i\vartheta_{\mathfrak p}}=\psi(\mathfrak p)$
for the unitary $\psi$ of Lemma~\ref{lem:diag}. Since $\psi^m$ has non-trivial infinity type for every $m\ne0$, the
$L$-functions $L(s,\psi^m)$ are entire and non-vanishing on $\Re s=1$~\cite{Hecke}, and the prime number theorem for
them (see~\cite[Ch.~5]{IK}) together with Weyl's criterion shows that the angles $\vartheta_{\mathfrak p}$ are
equidistributed over prime ideals ordered by norm; so $\theta=\frac12\cdot\frac4\pi=\frac2\pi$ and the
exponent is $-2+4/\pi+2\epsilon\approx-0.727+2\epsilon$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

The case $w=2$ is Proposition~\ref{prop:w2}. Let $w\ge4$ and suppose $\sum a(n)/n!\in\QQ$. Let $N_t=A+Qt$ and
\[
Y_X=\frac1X\sum_{t<X}V(N_t)\lambda(N_t+s^*).
\]
By Proposition~\ref{prop:survivor} and (D), $|V(N_t)\lambda(N_t+s^*)|\ll N_t^{-1+2\epsilon}$, so $Y_X\to0$. On the
other hand, by Lemma~\ref{lem:isolated},
\[
\begin{split}
Y_X={}&B^{K+1}\lambda(B)^2\cdot\frac1X\sum_{t<X}\lambda(m_t)^2\\
&+\sum_{s\ne s^*}C_s\cdot\frac1X\sum_{t<X}\lambda(N_t+s)\lambda(N_t+s^*).
\end{split}
\]
For each of the finitely many $s\ne s^*$, the inner average is bounded in absolute value by
\[
\frac1X\sum_{n\le A+QX+\max s}|\lambda(n)\lambda(n+|s-s^*|)|,
\]
which tends to $0$ by Lemma~\ref{lem:off} because $Q$ is fixed. The first term tends to
$B^{K+1}\lambda(B)^2\mu_{f,Q'}$ by Lemma~\ref{lem:diag}. The lemma applies since $\gcd(c,Q')=1$, and in the CM case
$\gcd(Q',d_{\mathbf K})=1$: indeed $Q'=B\prod_{e\ne0}p_e^2$ and $p_e\equiv B\equiv1\pmod{|d_{\mathbf K}|}$ since
$|d_{\mathbf K}|\mid D$, so no prime factor of $d_{\mathbf K}$ divides $Q'$. (The prime factors of the $p_e$ need not be
$\equiv1\pmod{|d_{\mathbf K}|}$.) The limit is non-zero because $a(B)\ne0$. This contradiction proves
Theorem~\ref{thm:main}. \qed

The properties of $a$ used are: (M), (D), $a(p_e)\in\ZZ$, $a(B)\ne0$ for one admissible $B$, a positive
reduced-class mean of $\lambda^2$, and $\sum_{n\le x}|\lambda(n)\lambda(n+h)|=o(x)$.

\section{Means instead of correlations: \texorpdfstring{$\sum\varphi(n)^k/n!$}{sum phi(n)\^{}k/n!}}\label{sec:phi}

For positive numerators Tokengrinder's Step~4 applies directly once the progression means are known. We record the
totient case, which we obtained by transferring~\cite{Tokengrinder} before the argument above. This section uses
Tokengrinder's parameters ($D=F!$ and $B=1+KDF$, with $B$ not required to be prime), not
Definition~\ref{def:params}: no condition $a(B)\ne0$ and no reduced isolated class are needed here.

\begin{theorem}\label{thm:phi}
For every $k\ge1$, $\sum_{n\ge1}\varphi(n)^k/n!$ is irrational.
\end{theorem}

\begin{proof}
For $k\le2$ there is a direct argument with $n=p$, $p\ge5$ prime. For $k=2$,
\[
T(p)=(p-2)+\frac1p+\frac{\varphi(p+1)^2}{p(p+1)}+\sum_{r\ge3}\frac{\varphi(p+r-1)^2}{p(p+1)\cdots(p+r-1)},
\]
the third term lies in $(0,\frac14+\frac1{4p}]$ because $p+1$ is even, and the last sum is at most $2/p$; so
$T(p)-(p-2)\in(\frac1p,\frac14+\frac{13}{4p})\subset(0,1)$ and $T(p)\notin\ZZ$. For $k=1$ similarly $T(p)\in(0,1)$.

For general $k$ take Tokengrinder's grid with $K=k$ (so $\varphi(m)^k/m^{k+1}=\rho(m)/m$ with $\rho(m)=(\varphi(m)/m)^k$);
Steps (1)--(3) apply verbatim, since they use only multiplicativity and $\varphi(m)^k\le m^k$, and give
$\sum_{e,j}c_{e,j}\rho(N_t+s_{e,j})\to0$. Write $\rho=1*g$ with $g$ supported on squarefree $d$ and
$g(q)=(1-1/q)^k-1\in(-k/q,0)$, so $\sum_d|g(d)|/d<\infty$. By dominated convergence (for $A\ge1$, which holds since all
shifts are positive, the $d$-th term of $X^{-1}\sum_{t<X}\rho(Qt+A)$ is at most $2|g(d)|(Q+A)/d$, because a divisor
$d$ of $Qt+A\ge1$ is at most $QX+A$) the progression means
$\mu(Q,A)=\lim_X X^{-1}\sum_{t<X}\rho(Qt+A)$ exist and equal $\sum_dg(d)\,\mathbf 1[\gcd(d,Q)\mid A]\gcd(d,Q)/d$, which
factors as $\prod_{q\mid(Q,A)}(1-1/q)^k\prod_{q\nmid Q}(1+g(q)/q)>0$. For a prime $L\nmid Q$ and $B'\equiv A\pmod Q$,
splitting $d=Ld'$ gives $\mu(QL,B')=\mu(Q,A)\,(1+\mathbf 1[L\mid B']g(L))/(1+g(L)/L)$. Tokengrinder's fresh-prime step
(choose $L$ larger than $Q$ and all shifts, and two residues $v_0,v_1$ mod $L$ such that $L$ divides none, resp.\ only
the isolated one, of the $N+s$) then yields $C_{s^*}\,\mu(Q,A+s^*)\,g(L)/(1+g(L)/L)=0$, which is false.
\end{proof}

The same argument covers Jordan totients, whose $g$ is again supported on squarefrees; for these see also
\cite{TH511}.

\section{Remarks}\label{sec:remarks}

\subsection*{Controls} Each step must fail on a numerator with a rational sum. The sequence $n^k-B_k$ ($B_k$ the Bell
number; the sum is $B_k$) is not multiplicative, so the rescaling in Proposition~\ref{prop:survivor} fails; its
multiplicative part $n^k$ has $\lambda\equiv1$ and violates Lemma~\ref{lem:off}. The sharp control for Step~$4'$ is
$a(n)=(-1)^{n+1}n^2$: it is multiplicative, $|a(n)|\le n^2$, and $\sum a(n)/n!=0$. The grid, the isolated term and the
diagonal all go through (the class mean of $\lambda^2$ is $1$), but $\lambda(n)\lambda(n+h)=(-1)^h$, so the
off-diagonal does not decay; in Holowinsky's bound $|\lambda(p)|=1$ gives $\theta=1$. In fact $V\equiv0$
identically, which is stronger than $\E[V\lambda(N+s^*)]=0$. Here $\kappa=2$ is an integer, so this control runs
through the integral-$\kappa$ version of Steps (1)--(3) (Tokengrinder's scale, $K=2$, survivor of size $1/N$), not
through the half-integral set-up $K=(w-2)/2$ of \S\S\ref{sec:grid}--\ref{sec:survivor}. Finally, for a CM form and an inert prime $B$ one has $a(B)=0$, and
Remark~\ref{rem:CM} shows that split $B$ alone is not enough.

\subsection*{Numerics} The following checks are numerical only and are not used in any proof; the scripts are
available from the author. For $\tau$ the mean of $\lambda^2$ up to $10^7$ is $0.38409$, equal across reduced classes
modulo $q\in\{5,7,8,9,11,12\}$ after the local factor $q/(\varphi(q)E_q)$, where
$E_q=\prod_{p\mid q}\sum_{k\ge0}\lambda(p^k)^2p^{-k}$, to within a relative spread of $7\cdot10^{-4}$; signed shifted means are below
$2\cdot10^{-5}$, while the absolute $h=1$ correlation decays slowly ($0.187$ at $10^5$, $0.169$ at $10^7$),
consistent with $(\log x)^{-0.30}$. For the newform of weight $4$ and level $8$ (where $K=1$) we computed the full grid:
the predicted diagonal of $\E[V\lambda(N+s^*)]$ is $16.308$, observed $16.304$.

\subsection*{Further questions} (i) Newforms with non-trivial character and integer coefficients, such as the weight-$3$
CM form $\eta(4z)^6$, have integral $\kappa$ and a survivor of scale $N^{-1}$; we have not treated them.
(ii) Linear independence of $1$ and $\sum a_{f_i}(n)/n!$ for distinct newforms, in the style of~\cite{TH272}, would need
the cross-correlations $\sum\lambda_{f_1}(n)\lambda_{f_2}(n+h)$, which Holowinsky's bound also controls, together with
a diagonal for $\lambda_{f_1}\lambda_{f_2}$, which has mean $0$; a new idea is needed there.
(iii) Theorem~\ref{thm:main} with $n!$ replaced by $(n!)^2$ or by $\prod_{m\le n}(am+b)$.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}